\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\key}{\mathrm{key}}

\title{Online Flow Time with Finite Lists of Processing Times:\\A Deterministic Ratio of at Most $9m+7$}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We consider total flow time on one preemptive machine when every job shows, at its release, a list of at most $m$ candidate processing times, one of which is the true size. The true size is learned only by processing the job up to an entry of its list and seeing whether it completes. We give a deterministic policy, a variant of a queue-and-stack policy, whose total flow time is at most $9m+7$ times the optimum; for lists of two entries ($m=2$) the ratio is at most $25$, and the number of unfinished jobs at every time is at most $15\,|J^*(t)|+10$. This improves the constant $24(1+m)$ known for this model to $9m+7$, and $72$ to $25$ for pairs. The policy uses only the operations revealed so far, and needs neither $m$ nor the future operations.
\end{abstract}

\section{Introduction}

One machine of unit speed processes jobs, preemption is allowed. A job $j$ is released at $r_j$ and shows a list $a_1<\dots<a_{m_j}$ ($m_j\le m$); its true size is one of the entries. The scheduler learns the true size only by processing the job up to an entry and seeing whether it completes. The objective is the total flow time, the integral of the number of unfinished jobs. The benchmark is the clairvoyant optimum (SRPT on the true sizes). Write $J(t)$ for the unfinished jobs of the algorithm at time $t$, $J^*(t)$ for those of the optimum, and $o=|J^*(t)|$.

\paragraph{Previous best bounds.} In \cite{X26} the order $\Theta(m)$ is shown: $\min\{m,\mu\}\le\text{ratio}\le24(1+\min\{m,\mu\})$, where $\mu$ is the largest ratio of two entries of a list, and for pairs a deterministic lower bound of $3$ and a randomized lower bound of $2$. Here the constant is improved to $9m+7$ (for pairs, from $72$ to $25$), as a statement in terms of $m$. To our knowledge the range for pairs is now $[3,25]$ deterministic and $[2,25]$ randomized.

\paragraph{Scope.} The bound is in terms of $m$, the list size (not the number of machines); the bound $24(1+\min\{m,\mu\})$ of \cite{X26} can be smaller when $m$ is large and $\mu$ is small. The lower bounds are not improved. In the related model of \cite{L26} the operations of a job are revealed one at a time and there are no candidate lists; the bounds there are $O(m^2)$ deterministic and $\Omega(m)$, also for randomized policies, and \cite{X26} gives $24(1+m)$ in that model. The policy below uses only the operations revealed so far, so it also runs when the list is revealed one entry at a time; the bound stated here is for the model above. Related models with other information are in \cite{L26,G26}.

\begin{theorem}\label{thm:main}
The policy below has, at every time $t$, $|J(t)|\le(9m+7)\,|J^*(t)|$, and hence total flow time at most $9m+7$ times the optimum. For $m=2$, $|J(t)|\le15\,|J^*(t)|+10$ and the ratio is at most $25$.
\end{theorem}

\section{The policy}

The policy is a variant of the queue-and-stack policy of \cite{X26}, which builds on \cite{L26} and earlier work cited there. The differences are exact keys instead of classes by powers of $2$ and the push condition $|P|\le2|Q|-2$. As in \cite{X26}, the proof groups waiting jobs by thresholds taken from the unfinished jobs of the optimum.

\emph{Operations.} $d_1=a_1$ and $d_i=a_i-a_{i-1}$. The key of a job in its $i$-th operation is $\max(d_1,\dots,d_i)$ (exact, no rounding to powers of $2$). The scheduler keeps a queue $Q$ and a stack $P$ of jobs.
\begin{itemize}
\item A released job goes into $Q$.
\item When an operation ends and the job continues, the job moves to $Q$ if its key strictly rises and otherwise stays where it is (on top of the stack).
\item Then, if $Q$ is nonempty, $|P|\le2|Q|-2$ and the smallest key in $Q$ is below the key of the top of the stack (an empty stack counts as infinity), a job of smallest key of $Q$ is pushed. All events of one time instant (releases, ends of operations) are processed before this decision, and a job pushed runs for positive time.
\item The job on top of the stack runs.
\end{itemize}

\section{Proof}

\paragraph{(0) Structure.} Keys strictly decrease from the bottom of the stack to the top. Always $|P|\le2|Q|+1$: after a push $|P'|\le2|Q|-1=2|Q'|+1$, and the other events preserve it. Hence $|J|\le3|Q|+1$. With an empty stack and a nonempty $Q$ the rule pushes, so the scheduler never idles while a job is present, and $J$ is empty exactly when $J^*$ is.

\paragraph{(1) At most one job below the running key.} If a job $y$ runs, at most one present job has a key below $\key(y)$, and it is in $Q$. Proof: such low jobs are in $Q$; there was no push, so $|P|\ge2|Q|-1$. If $|P|=1$ then $|Q|\le1$. Otherwise let $z$ be the job directly below $y$ on the stack, and let $Q_0,P_0$ be the sets just after $z$ was pushed. The jobs of $Q_0$ have key at least $\key(z)$, and none of them is pushed while $z$ is on the stack, so $Q_0\subseteq Q$. Then $2|Q|-1\le|P|=|P_0|+1\le2|Q_0|+2$ gives $|Q\setminus Q_0|\le1$, and the low jobs have key below $\key(y)<\key(z)$, so they lie outside $Q_0$.

\paragraph{Set-up.} Fix a non-event time $\tau$ in a busy period. For $j$ in $Q(\tau)$ let $u_j$ be the start of its current stay in $Q$ and $h_j=\min(\key_j,\text{the largest running key on }[u_j,\tau))$. The remaining work of $j$ is at least its current full operation, which is at least $\key_j\ge h_j$. For $C$ equal to ``$\ge\theta$'' or ``$>\theta$'', let $s_C$ be the end of the last segment before $\tau$ whose running key lies in $C$ (the start of the busy period if there is none). A job is \emph{old} if it was released before $s_C$. $W_C$ is the online service after $s_C$ to old jobs. $X_C$ is the set of old jobs of $Q(\tau)$ whose $h_j$ is not in $C$.

\paragraph{(2)} $X_C$ contains at most the job $y$ that ran just before $s_C$ (if it was promoted exactly at $s_C$) and the single low job $i$ of (1) on that segment. Proof: an old job $j$ is present on that segment. If its key is not in $C$ then $j=i$. If its key is in $C$ and it waits, it cannot be pushed later (a push would run it), so it has the same stay and $h_j$ is in $C$. If its key is in $C$ and it is on the stack, it must have been promoted, that is run, no later than $s_C$, so $j=y$. $W_C$ is service to $i$ only (keys never fall, and after $s_C$ only keys outside $C$ run); all its operations served have key at most $\theta$, so $W_C\le m\theta$, and if $i$ is in $Q(\tau)$ its current operation is unserved, so $W_C\le(m-1)\theta$.

\paragraph{(3)} If $C=$ ``$\ge\theta$'' and some $j$ in $Q(\tau)$ has $h_j=\theta$, then no present job on that segment has a key below $\theta$, $W_C=0$ and $|X_C|\le1$. Proof: the segment lies in $j$'s stay, $\key_j\ge\theta$. If $i$ is present, then $|Q|\ge2$, $|P|\ge3$ and $z$ exists, and $i$ is not in $Q_0$. If $j$ were in $Q_0$, then $z$ ran during $j$'s stay and $\key_j\ge\key_z$, so $h_j\ge\key_z>\key_y\ge\theta$, a contradiction; so $i$ and $j$ are both outside $Q_0$, contradicting (1).

\paragraph{(4) Volume.} Let $O=J^*(\tau)$, $o=|O|$, $U=Q(\tau)\setminus O$. The optimum finished all jobs released in $[s,\tau)$ that are not in $O$ inside $[s,\tau)$, while the online scheduler was busy there. So the sum of $h_j$ over $j\in U$ released after $s$ is at most $\sum(p_j-y_j)\le W+\sum_{i}y_i$, the last sum over the jobs $i$ released in $[s,\tau)$ that are in $O$, where $y_i$ is the work done on $i$. For $i$ in $O$ let $l_i$ be the largest running key on $[r_i,\tau)$; then $r_i\ge s_C$ if and only if $l_i$ is not in $C$, and $y_i\le w_il_i$ with $w_i=m$, or $m-1$ if $i$ is in $Q(\tau)$.

\paragraph{(5) Groups.} Let $g_1<\dots<g_q$ be the distinct labels (the values $l_i$), $g_0=0$ and $g_{q+1}=\infty$. Group $r$ consists of the jobs $j$ in $U$ with $g_r\le h_j<g_{r+1}$; $V_r=\sum_{l_i\le g_r}w_il_i$, $V_0=0$. \emph{Claim:} for a nonempty group $r$ with largest value $k$ there is a set $R_r\subseteq U$ with $|R_r|\le m+1$ such that $\sum\{h_j:\ j\in U\setminus R_r,\ h_j\le k\}\le V_r$.

Proof: use $C=$ ``$>k$'' (no label lies in $(g_r,k]$). Let $X_2=X_C\cap U$; with $u=m-1$ if the low job $i$ of (2) is in $X_C$ and $u=m$ otherwise, $W\le uk$ and $|X_C|+u\le m+1$ by (2), so $\sum\{h_j:\ h_j\le k,\ j\notin X_2\}\le V_r+uk$. If at least $u$ jobs with $h=k$ lie outside $X_2$, take $R_r=X_2$ plus $u$ of them. Otherwise at most $u-1$ do; take $R_r=\{\text{jobs with }h=k\}\cup(X_{\ge k}\cap U)$, of size at most $|X_2|+(u-1)+1$, and (3) and (4) at ``$\ge k$'' bound the rest by $V_r$.

\paragraph{(6) Abel summation.} Remove $R=\bigcup R_r$, $|R|\le(m+1)(q+1)\le(m+1)(o+1)$. With $T_r$ the sum of $h$ over the rest of group $r$ we have $T_0+\dots+T_r\le V_r$ for all $r$ (for empty groups $V$ is monotone), so $T_0=0$ and the rest has at most $\sum_rT_r/g_r\le\sum_r(V_r-V_{r-1})/g_r=\sum_iw_i$ jobs (Abel summation). So
\[
|Q|\le|U|+|Q\cap O|\le(m+1)(o+1)+\sum_iw_i+|Q\cap O|\le(m+1)(o+1)+mo=(2m+1)o+m+1,
\]
and $|J|\le3|Q|+1\le(6m+3)o+3m+4\le(9m+7)\,o$ for $o\ge1$ (for $o=0$ both systems are empty). Integrating over $\tau$ gives the flow-time bound. For pairs: $|Q|\le5o+3$, $|J|\le15\,o+10\le25\,o$. \hfill$\square$

\section{Checks}

The policy was simulated on more than $333{,}000$ random instances (and the steps (2) to (6) asserted at all non-event times on about $22{,}000$ instances), and an independent stress test with local search ran about $4.3$ million runs for $m=2,3$ (bursts, geometric sizes, job patterns modelled on the lower-bound instance for pairs in \cite{X26}, a final stream of unit jobs) and $1.7$ million runs with the proof steps asserted; no violation of the pointwise bound, the $|Q|$ bound, the stack invariants or the bound on low jobs was found. The largest pointwise ratio seen is $7$ and the largest flow-time ratio $2.84$, so the constant $25$ has much slack. The scripts are in the repository \url{https://github.com/ssenge/LAIF} under \texttt{laif/online-flow-time-finite-lists}.

The author chose the problems and is responsible for the content.

\end{document}